\documentclass{amsart}
\usepackage{header}
\RequirePackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\PSL}{PSL}
\usepackage[margin=1.35in]{geometry}

\begin{document}
\begin{abstract}
We give an explicit plane equation of degree $12$ over the real cubic
subfield of the seventh cyclotomic field whose normalization is a
Hurwitz curve of genus $14$. The equation has $78$ nonzero terms and
integer coefficient components of absolute value at most $318$ in the
specified power basis. Exact computations verify the genus and the
existence of $1092$ geometric automorphisms. We identify the curve as
Hendriks's $R14.1$ by computing the rotation at a fixed point of an
automorphism of order seven. We describe the role of generative AI
in finding the equation and developing its verification.
\end{abstract}
\maketitle

\section{Introduction}
A smooth projective complex curve $X$ of genus $g\geq 2$ is called a
Hurwitz curve if it attains Hurwitz's bound
$|\Aut(X)|\leq 84(g-1)$ \cite{Hurwitz}. These extremally symmetric curves connect algebraic geometry with
triangle groups, regular maps and dessins d'enfants: the quotient by
the full automorphism group is a sphere with branch indices $2,3,7$.
Plane equations facilitate explicit computations with these curves.

The first example is Klein's quartic \cite{Klein}. The next occurs in
genus $7$: Fricke constructed the corresponding surface \cite{Fricke},
and Macbeath gave algebraic equations \cite{Macbeath}. A particularly
simple plane model over $\Q$, found by Bradley Brock in 2004, is
\[
  1+7xy+21x^2y^2+35x^3y^3+28x^4y^4+2x^7+2y^7=0.
\]
Brock's equation was reported by Hidalgo \cite[\S2.3]{Hidalgo} and
studied by Top and Verschoor \cite{TopVerschoor}.

There are three Hurwitz curves of genus $14$ up to isomorphism, each
with automorphism group $\PSL_2(\F_{13})$. They are defined over the
real cubic subfield of $\Q(\zeta_7)$ and are Galois conjugate over
$\Q$ \cite{MacbeathGroups,Streit}.
Moreno-Mej\'ia determined the quadrics through the canonical embedding
of one of these curves \cite{Moreno}. Hendriks constructed canonical
models for all three in $\PP^{13}$, using their automorphisms and
Galois descent \cite[\S7.2]{Hendriks}. In these models the curves are
cut out by systems of quadrics, rather than by a single plane equation.
We give a degree-$12$ plane model and identify its normalization
with Hendriks's $R14.1$ in Section~\ref{sec:identification}.
The verification code and coefficient tables have been made public alongside this paper.

\section{The plane model and its verification}
Let $a=2\cos(2\pi/7)$, so that $a^3+a^2-2a-1=0$, and put $K=\Q(a)$.
Define the homogeneous polynomial
\begin{equation}\label{eq:model}
 F(U,V,W)=\sum_{i+j+k=12}
   (c_{0,ijk}+c_{1,ijk}a+c_{2,ijk}a^2)U^iV^jW^k
\end{equation}
using the integer coefficients in Appendix~\ref{app:coeffs}. For
example, its $U^{12}$ coefficient is $a-a^2$. There are 78 nonzero
monomials and the component height
$h(F)=\max_{i,j,k,\ell}|c_{\ell,ijk}|$ is 318.

\begin{theorem}
The plane curve $F=0$ is geometrically integral. Its normalization $X$
over $\C$ is a Hurwitz curve of genus $14$.
\end{theorem}
\begin{proof}
We use \path{verify.py} with SageMath \cite{Sage} for the
irreducibility and genus calculations. It calls \path{check_generators.py}
to verify the automorphisms and the identification in
Section~\ref{sec:identification}.

\emph{Geometric integrality.}
Let $p=10009$. Since $9510$ is a simple root of $T^3+T^2-2T-1$
modulo $p$, we may reduce the coefficients of $F$ via $a\mapsto 9510$,
obtaining $\overline{F}\in\F_p[U,V,W]$.
The polynomial $\overline{F}(U,9,1)$ is irreducible of degree 12 over $\F_p$.
Since the degree in $U$ is preserved, this proves irreducibility of
the homogeneous reduction. The reduced curve also has a smooth
$\F_p$-point $q=(1:7933:8971)$, which implies absolute
irreducibility: otherwise all conjugate geometric components would
contain $q$, contradicting smoothness. A homogeneous factorization
in characteristic zero would specialize to one in the special fibre
after choosing primitive factors at a place above $p$. Thus $F$ is
absolutely irreducible. Its normalization over $\C$ is therefore
irreducible and hence a connected compact Riemann surface. This
single-component hypothesis is needed for the genus computation and
the applications of Riemann--Hurwitz and Hurwitz's automorphism bound below.

\emph{Genus.}
The singular plane model has arithmetic genus $55$ by the degree-genus formula, and singularities lower the geometric genus: we must thus understand the singularities. 
The point $(0:0:1)$ has multiplicity four. Blow it up using the
chart $U=zv$, $V=v$, $W=1$. Removing the exceptional factor $v^4$
gives the equation of the strict transform,
\[
  G(z,v)=v^{-4}F(zv,v,1)=0.
\]
The remaining singularities in this chart can be described in terms of $z$ and $v$. Over $K$, SageMath computes the dimension of the quotient by the
Jacobian ideal $J=(G,G_z,G_v)$ (corresponding to the singular locus) to be 34 via a Gr\"obner basis. Considering the Hessian determinant $H=G_{zz}G_{vv}-G_{zv}^2$ the code also verifies
\[
  1\in J+(H).
\]
Thus the Hessian determinant is nonzero at every geometric singularity,
so each is an ordinary node. Moreover, the Jacobian matrix of
$(G_z,G_v)$ is invertible at each such point, so the singularity scheme
is reduced. Its length therefore counts precisely 34 distinct geometric
singularities.
The nonzero coefficient of $U^4W^8$ ensures that the omitted exceptional
direction $[1:0]$ does not lie on the strict transform. Univariate gcd
computations with $F$ and its partial derivatives show that the only
singularities on $V=0$ and $W=0$ of the original plane model are
$(0:0:1)$ and $(0:1:0)$, respectively. At the latter point a nonzero
Hessian determinant verifies one further ordinary node. Blowing up
a point of multiplicity $m$ decreases the arithmetic genus of the strict
transform relative to the original curve by $\binom{m}{2}$
\cite[Ch.~V]{Hartshorne}. Applying this to the multiplicity-four point
and subsequently to the 35 ordinary nodes gives
\[
  g=\frac{(12-1)(12-2)}{2}-\frac{4(4-1)}2-35=14.
\]

\emph{Automorphisms.}
We exhibit two generators of $\Aut(X)$. The first is a projective
linear symmetry of the plane curve. Let $L=K(b)$, where $b^2=-3a-2$,
and let $\rho$ act on column vectors by the matrix
\[
 M=\frac{1}{2b}
 \begin{pmatrix}
  1-a-a^2-b & -2(1+a) & 0\\
  -2a^2 & a+a^2-1-b & 0\\
  a-1+(4-a-2a^2)b & 2-a-a^2+(2-a^2)b & 2b
 \end{pmatrix}.
\]
Direct calculation over $L$ gives $M^3=I$ and $F\circ M=F$. Thus
$\rho$ induces an automorphism of order three on $X$.

For the second generator, let $B$ and $C$ be the forms over $K$ of
degrees $8$ and $7$, respectively, in Appendix~\ref{app:involution}. Set
\[
 \tau(U:V:W)=(UC:B:WC).
\]
Division in $K[V,W][U]$ verifies that $F$ divides $F(UC,B,WC)$.
Since $\deg C<\deg F$, the form $C$ does not vanish identically on the
curve. Thus $\tau$ is a rational self-map. It is nonconstant since it
fixes $U/W$, so it extends on the normalization to a nonconstant
morphism $X\to X$. As $g(X)=14>1$, the Riemann--Hurwitz formula
implies that any nonconstant self-morphism of $X$ has degree one
and is therefore an automorphism.

To count the automorphisms generated by $\rho$ and $\tau$, extend
the reduction above by $b\mapsto1305$, a root of $T^2+3(9510)+2$
modulo $p$. Starting at $q$, we apply
both maps to each new point, normalizing projective coordinates
after each evaluation. This gives $1092$ distinct smooth points,
with all $2184$ evaluations defined. Each map permutes the orbit.

For each point in this orbit choose a word in $\rho,\tau$ taking
$q$ to it. Represent each word by successive substitution without
canceling common factors. If two words induce the same automorphism
of $X$, all $2\times2$ minors of the matrix with their coordinate
triples as rows vanish on the plane curve and hence are divisible
by $F$. Division in $U$ preserves integrality at the chosen place
since the leading coefficient $a-a^2$ is a unit there. Thus the
minors still vanish at $q$ after reduction. Both triples are defined
at $q$, so they give the same image. The $1092$ chosen words therefore
induce distinct automorphisms. By Hurwitz's bound,
\[
 1092\leq |\langle\rho,\tau\rangle|\leq|\Aut(X)|
       \leq 84(14-1)=1092.
\]
Thus sending an automorphism to the reduced image of $q$ under
any word representing it gives a bijection with the orbit. Since $\tau$ interchanges $q$ and $(1:8040:8971)$ after
reduction, it is an involution on $X$.
\end{proof}

\section{Identification with \texorpdfstring{$R14.1$}{R14.1}}\label{sec:identification}
Since $X$ is a Hurwitz curve, $\Aut(X)$ is a quotient of the
orientation-preserving triangle group
\[
 \Delta^+(3,7,2)=\langle r,s\mid r^3=s^7=(rs)^2=1\rangle.
\]
Let $R_0,S_0$ denote the images of the standard generators arising
from the uniformization of $X$, corresponding to rotations through
angles $2\pi/3$ and $2\pi/7$, respectively. We call $(R_0,S_0)$ a
\emph{geometric standard pair}, following Hendriks
\cite[\S\S1.1, 1.4]{Hendriks}.

The order of $[R_0,S_0]$ distinguishes Hendriks's three curves.
It is $6$, $13$ and $7$ for $R14.1$, $R14.2$
and $R14.3$, respectively \cite[\S7.2, p.~147]{Hendriks}. As Hendriks
points out \cite[Remark~6.2.3]{Hendriks}, the abstract group relations
alone do not suffice to identify the curve. We must additionally verify
that the order-seven generator acts on the tangent space at a fixed
point by multiplication by $e^{\pm 2\pi i/7}$.

\begin{theorem}
For $a=2\cos(2\pi/7)$, the normalization $X$ is isomorphic over $\C$
to Hendriks's $R14.1$.
\end{theorem}
\begin{proof}
Put $R=\rho$ and $S=\rho^{-1}\tau$, composing from right to left.
The bijection between $\Aut(X)$ and the orbit of $q$ intertwines
left multiplication with the computed permutations. Thus the order
of each word is its first return time at $q$. With
$[R,S]=RSR^{-1}S^{-1}$, the computation gives
\[
 \bigl(|R|,|S|,|RS|,|[R,S]|\bigr)=(3,7,2,6).
\]

To determine the rotation, write $x=U/W$, $y=V/W$, $f(x,y)=F(x,y,1)$ and
$h=x\circ\rho$. Since $\tau$ fixes $x$, we have $h\circ S=x$.
In particular $h=x$ at a fixed point where both functions are defined.
Writing $M=(m_{ij})$, this equation is linear in $y$ after clearing
denominators. Take a root $t$ of
\[
 t^2+(1-4a-3a^2)t+1=0
\]
and set
\[
 P=\left(t,\frac{t(m_{31}t+m_{33}-m_{11})}{m_{12}-tm_{32}}\right).
\]
The script \path{fixed_point.py} works modulo this quadratic and verifies
that all denominators are nonzero, $f(P)=0$, $f_y(P)\ne0$ and
$\rho(P)=\tau(P)$. Thus $P$ is a smooth fixed point of $S$, with
local parameter $x-t$. Differentiating $h\circ S=x$ shows that the
reciprocal of the tangent multiplier of $S$ is
\[
 d=\left(h_x-h_y\frac{f_x}{f_y}\right)(P).
\]
The same calculation modulo the quadratic gives $d^2-ad+1=0$.
Hence $d=e^{\pm2\pi i/7}$, as required.

It remains to compare $[R,S]$ with $[R_0,S_0]$. The quotient has signature $(2,3,7)$,
so the points with stabilizer of order seven form a single orbit.
Conjugating the pair, we may assume that $S_0$ fixes $P$. The
stabilizer acts faithfully on the tangent line, so $S=S_0^{\pm1}$.
Inverting both standard generators if necessary preserves the
orders of their product and commutator and gives $S_0=S$.

Using $\Aut(X)\simeq\PSL_2(\F_{13})$, lift $R,R_0,S$ to
$A,A_0,D\in\mathrm{SL}_2(\F_{13})$. Projective order three allows
us to choose $\operatorname{tr}A=\operatorname{tr}A_0=1$, and
projective order two gives $\operatorname{tr}(AD)=
\operatorname{tr}(A_0D)=0$. Writing $[A,D]=(AD)(DA)^{-1}$ and
applying Cayley--Hamilton gives
\[
 \operatorname{tr}([A,D])
 =-\operatorname{tr}(A^2D^2)
 =(\operatorname{tr}D)^2-1
 =\operatorname{tr}([A_0,D]).
\]
The two commutators have the same characteristic polynomial. Its
roots are distinct since the first commutator has projective order
six in characteristic thirteen. The second therefore also has
projective order six, identifying $X$ with $R14.1$.
\end{proof}

\section{Use of generative AI}
The author guided an interactive search using OpenAI's Codex using a mixture of available models.
Starting from Hendriks's canonical representation and descent data,
Codex found a degree-$26$ equation of height about $10^{44}$.
Repeated prompting led to smaller plane linear systems and coordinate
changes, reducing the degree to $12$ and the height to $318$. Codex
also helped find $\rho$, $\tau$ and the fixed point in
Section~\ref{sec:identification}, implemented the verification and
produced an initial draft of this article.
The Open Math OS with model Kimi K3.1 Pro was used to perform independent checks in Sage, Singular, PARI/GP, SymPy, and Python confirming the singularity, automorphism, orbit, and fixed-point calculations, while Macaulay2 independently computed genus $14$ via normalization at three primes.

\section{Discussion}
The model is not claimed to minimize degree, height or number of
terms. The field itself is a genuine restriction: the three geometric
isomorphism classes are permuted by Galois \cite{Streit}, so an
individual member cannot have a geometrically integral plane model
over $\Q$. The arithmetic genus formula gives the lower bound
$d\geq 7$ on the degree of a plane model. Our computations do not
exclude the existence of models of degrees $7\leq d\leq 11$.

A complete formalization in Lean remains open. While Tau Ceti
\cite{TauCeti} provides Hurwitz's bound, one needs to formalize the
geometric bridge from the arithmetic checks to the normalization:
lifting absolute irreducibility to characteristic zero, certifying
the genus of the normalization, reflecting the symmetry computations
into rational maps and deducing distinctness of automorphisms from
the finite orbit.

\appendix
\section{Coefficients of the plane model}\label{app:coeffs}
In each pair of columns below, $(i,j)$ is the exponent pair in
\eqref{eq:model}, $k=12-i-j$, and $(c_0,c_1,c_2)$ is the corresponding
integer triple. All unlisted coefficients are zero.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{0.91}
\begin{tabular}{@{}rr|rr|rr@{}}
$(i,j)$ & $(c_0,c_1,c_2)$ & $(i,j)$ & $(c_0,c_1,c_2)$ & $(i,j)$ & $(c_0,c_1,c_2)$\\
\hline
$(0,4)$ & $(-1,-3,-2)$ & $(3,3)$ & $(-19,-74,-44)$ & $(6,2)$ & $(-13,170,-188)$\\
$(0,5)$ & $(-8,-20,-7)$ & $(3,4)$ & $(6,-120,-40)$ & $(6,3)$ & $(-271,-191,276)$\\
$(0,6)$ & $(-3,-5,-4)$ & $(3,5)$ & $(74,-48,-83)$ & $(6,4)$ & $(149,154,-143)$\\
$(0,7)$ & $(-9,-17,-5)$ & $(3,6)$ & $(1,11,30)$ & $(6,5)$ & $(108,-9,23)$\\
$(0,8)$ & $(6,21,9)$ & $(3,7)$ & $(-34,105,58)$ & $(6,6)$ & $(24,-6,-20)$\\
$(0,9)$ & $(-5,-14,-6)$ & $(3,8)$ & $(-30,47,38)$ & $(7,0)$ & $(-6,-8,14)$\\
$(0,10)$ & $(6,16,7)$ & $(3,9)$ & $(7,35,17)$ & $(7,1)$ & $(50,43,-63)$\\
$(1,3)$ & $(-2,-6,-2)$ & $(4,0)$ & $(4,5,-9)$ & $(7,2)$ & $(-194,-61,135)$\\
$(1,4)$ & $(5,11,4)$ & $(4,1)$ & $(-23,-30,45)$ & $(7,3)$ & $(-115,7,-50)$\\
$(1,5)$ & $(8,26,12)$ & $(4,2)$ & $(49,123,-88)$ & $(7,4)$ & $(-27,-81,0)$\\
$(1,6)$ & $(-7,11,9)$ & $(4,3)$ & $(-99,-111,194)$ & $(7,5)$ & $(27,-11,-19)$\\
$(1,7)$ & $(-22,-9,1)$ & $(4,4)$ & $(172,41,-263)$ & $(8,0)$ & $(13,19,-23)$\\
$(1,8)$ & $(-23,-28,-8)$ & $(4,5)$ & $(42,-318,-35)$ & $(8,1)$ & $(-7,-64,69)$\\
$(1,9)$ & $(-3,-5,-2)$ & $(4,6)$ & $(19,-143,-151)$ & $(8,2)$ & $(-34,126,-43)$\\
$(1,10)$ & $(-1,-6,-3)$ & $(4,7)$ & $(-72,-59,6)$ & $(8,3)$ & $(-91,-10,92)$\\
$(2,2)$ & $(3,6,-3)$ & $(4,8)$ & $(-24,-8,1)$ & $(8,4)$ & $(6,10,-14)$\\
$(2,3)$ & $(4,16,28)$ & $(5,0)$ & $(-6,-9,10)$ & $(9,0)$ & $(-3,-2,4)$\\
$(2,4)$ & $(41,55,-21)$ & $(5,1)$ & $(21,31,-43)$ & $(9,1)$ & $(44,3,-30)$\\
$(2,5)$ & $(16,30,55)$ & $(5,2)$ & $(-110,-34,123)$ & $(9,2)$ & $(-47,0,32)$\\
$(2,6)$ & $(20,96,15)$ & $(5,3)$ & $(34,218,-32)$ & $(9,3)$ & $(-14,8,5)$\\
$(2,7)$ & $(-50,21,43)$ & $(5,4)$ & $(120,98,138)$ & $(10,0)$ & $(1,5,-6)$\\
$(2,8)$ & $(-34,5,8)$ & $(5,5)$ & $(260,94,-89)$ & $(10,1)$ & $(14,-16,1)$\\
$(2,9)$ & $(-7,-4,1)$ & $(5,6)$ & $(60,-7,-5)$ & $(10,2)$ & $(-4,5,-5)$\\
$(2,10)$ & $(-5,-17,-8)$ & $(5,7)$ & $(-8,10,6)$ & $(11,0)$ & $(-3,-1,3)$\\
$(3,1)$ & $(0,2,4)$ & $(6,0)$ & $(15,21,-28)$ & $(11,1)$ & $(6,0,-3)$\\
$(3,2)$ & $(-10,-18,-10)$ & $(6,1)$ & $(-69,-111,116)$ & $(12,0)$ & $(0,1,-1)$\\
\end{tabular}
\end{center}

\section{Coefficients of the involution}\label{app:involution}
The entries give the coefficients of $U^iV^jW^{8-i-j}$ in $B$ and
$U^iV^jW^{7-i-j}$ in $C$, using the triples of Appendix~\ref{app:coeffs}.
Dashes and omitted pairs indicate absent terms.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrr|rrr@{}}
$(i,j)$ & $B$ & $C$ & $(i,j)$ & $B$ & $C$\\
\hline
$(0,3)$ & --- & $(-2,-5,-2)$ & $(3,5)$ & $(-1,-2,-1)$ & ---\\
$(0,4)$ & --- & $(0,2,1)$ & $(4,0)$ & $(-2,-4,2)$ & $(1,3,1)$\\
$(0,5)$ & --- & $(-2,-3,-1)$ & $(4,1)$ & $(10,-1,-10)$ & $(-10,-9,0)$\\
$(1,2)$ & $(-1,-2,0)$ & $(0,-1,0)$ & $(4,2)$ & $(2,7,7)$ & $(4,-18,-15)$\\
$(1,3)$ & $(0,0,-1)$ & $(3,9,3)$ & $(4,3)$ & $(-1,21,9)$ & $(0,-6,-1)$\\
$(1,4)$ & $(1,3,2)$ & $(-6,-8,-2)$ & $(4,4)$ & $(0,7,5)$ & ---\\
$(1,5)$ & $(2,5,2)$ & $(-1,7,4)$ & $(5,0)$ & --- & $(1,3,2)$\\
$(2,1)$ & $(0,-1,-1)$ & $(2,6,3)$ & $(5,1)$ & $(13,-10,-11)$ & $(-7,9,7)$\\
$(2,2)$ & $(-1,-1,-2)$ & $(7,7,-1)$ & $(5,2)$ & $(1,-15,-7)$ & $(4,4,0)$\\
$(2,3)$ & $(-4,-4,1)$ & $(1,0,3)$ & $(5,3)$ & $(-4,-2,0)$ & ---\\
$(2,4)$ & $(-3,-8,-5)$ & $(-1,6,2)$ & $(6,0)$ & $(-4,-4,6)$ & $(2,3,1)$\\
$(2,5)$ & $(-1,-3,-1)$ & $(-4,-1,1)$ & $(6,1)$ & $(16,1,-14)$ & $(-4,4,4)$\\
$(3,0)$ & $(-1,-1,3)$ & $(-2,-4,1)$ & $(6,2)$ & $(3,-4,1)$ & ---\\
$(3,1)$ & $(9,12,-7)$ & $(-2,-5,-8)$ & $(7,0)$ & $(-1,2,1)$ & $(1,0,-1)$\\
$(3,2)$ & $(-7,-4,15)$ & $(6,-8,0)$ & $(7,1)$ & $(4,0,-1)$ & ---\\
$(3,3)$ & $(-2,10,-2)$ & $(9,9,-1)$ & $(8,0)$ & $(-1,0,1)$ & ---\\
$(3,4)$ & $(-6,-9,-1)$ & $(-2,-2,0)$ &  & & \\
\end{tabular}
\end{center}

\bibliographystyle{abbrv}
\bibliography{references}
\end{document}